\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[letterpaper,textwidth=6.22in,textheight=9in]{geometry}
\usepackage{amssymb,booktabs}
\usepackage{xcolor}
\definecolor{link}{RGB}{0,96,84}
\usepackage[colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link]{hyperref}
\hypersetup{pdftitle={Sharp block bounds and the complexity of factoring permutations into short cycles},pdfauthor={ethduke},pdfsubject={Combinatorics and computational complexity},pdfkeywords={permutations, Cayley graphs, cycle factorization, parameterized complexity, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dist}{D_k}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\sub}[1]{\subsection*{#1}}
\newcommand{\Z}{\mathbb Z}
\title[Factoring permutations into short cycles]{Sharp block bounds and the complexity of factoring permutations into short cycles}
\author{ethduke}
\thanks{ORCID \href{https://orcid.org/0009-0009-3990-3016}{0009-0009-3990-3016}. Author profile at \href{https://github.com/ethduke}{github.com/ethduke}.}
\date{30 December 2026}
\begin{document}
\begin{abstract}
A move cyclically permutes between two and $k$ letters. We determine how many disjoint cycles of a permutation must be considered together to minimize the number of moves. The least universal block size is one for $2\le k\le4$, three for $k=5$, and $k-1$ for every $k\ge6$. The proof uses two entries of weight $-1$ and an exchange between minimal zero sums modulo $k-1$. The distance is computable in $2^{O(k)}n^{O(1)}$ time. Deciding whether it is at most $d$ is W[1]-hard in $d$ even when it is either $d$ or $d+1$. A polynomial-time algorithm uses at most four extra moves. We obtain a polynomial-time approximation scheme and exclude an efficient one unless FPT equals W[1]. Lean verifies the sharp bound for the permutation metric and key lemmas of the reductions and algorithms.
\end{abstract}
\maketitle

\section*{Can three swaps take just two moves?}
Suppose six cards are in the wrong places. The first two have traded places, as have the middle two and the last two. In one move we can choose up to five cards and pass them round a circle. Swapping the three pairs back separately takes three moves. Two suffice if we let the pairs interact. With the rightmost factor acting first,
\[
 (1\,2)(3\,4)(5\,6)=(1\,3\,5\,6)(1\,2\,6\,3\,4).
\]
To check the first pair, follow card one to two, where it stays, and card two to six and then to one. A single move cannot work because it would have to move all six cards.

Cicirello \cite[Section 3.2.3, equations (36)--(37)]{cic} used these three swaps to show how treating cycles separately can overestimate the distance. Even grouping two swaps leaves the cost at three, since two disjoint swaps cannot be a single move. How many cycles must we allow in a group to find a shortest solution? For a cap of five, three always suffice. For a cap of eleven, ten disjoint swaps can force us to group all ten.

\section{The distance and the size of an optimal block}
\sub{Two ways to count moves}
Fix $k\ge2$. A \emph{word} for $p\in S_n$ is a list of moves whose product is $p$, with the empty list allowed for the identity. Write $\dist(p)$ for the shortest word length. The distance from $x$ to $y$ is $\dist(x^{-1}y)$. Concatenating words gives the triangle inequality.

Call the nontrivial cycles in the disjoint cycle decomposition of $p$ its \emph{target cycles}. A move may use letters from several target cycles. Handling each target cycle $C$ separately gives Cicirello's $k$-cycle distance \cite[equation (35)]{cic}. For the relative permutation $p$ it is
\[
 \delta_k(p)=\sum_C\ceil{\frac{|C|-1}{k-1}}.
\]
Thus $\dist(p)\le\delta_k(p)$. In the opening example $\delta_5(p)=3$, yet each of the two displayed factors has $\delta_5$ equal to one. Thus $\delta_5$ violates the triangle inequality.

\sub{The cost of a block}
Put $r=k-1$. Give a target cycle of length $\ell$ weight $\ell+1$. For a nonempty group $A$ of target cycles, write $w(A)$ for their total weight. The block formula \cite{diam,repo} is
\begin{equation}\label{metric}
 \dist(p)=\min_{\mathcal P}\sum_{A\in\mathcal P} c(A),\qquad
 c(A)=\max\left\{\min(2,|A|),\ceil{\frac{w(A)-2}{r}}\right\},
\end{equation}
where $\mathcal P$ partitions the target cycles, counting equal lengths separately. The singleton partition costs exactly $\delta_k(p)$.

For the six cards, $r=4$ and each swap has weight three. A pair has weight six, so the ceiling in \eqref{metric} gives only one. The two-move minimum for a block of several cycles raises the price to two. The third swap brings the weight to nine, which still fits the two-move capacity $2r+2=10$. The third swap costs nothing extra.

\begin{theorem}\label{sharp}
The smallest integer $M(k)$ for which every permutation admits a minimizing partition in \eqref{metric} with at most $M(k)$ cycles in each block is
\[
 M(k)=\begin{cases}
 1&2\le k\le4,\\
 3&k=5,\\
 k-1&k\ge6.
 \end{cases}
\]
Every feasible partition can be refined to satisfy this bound without increasing its cost.
\end{theorem}

\begin{theorem}\label{hard}
For an explicitly given permutation the distance and a shortest word are computable in $2^{O(k)}n^{O(1)}$ time. For variable $k$, deciding $\dist(p)\le d$ is strongly NP-complete and W[1]-hard in $d$. The parameterized hardness holds for fixed-point-free permutations with all cycle lengths odd and strictly below $k$, an even budget $d\le k$, and $\dist(p)\in\{d,d+1\}$.
\end{theorem}

\begin{theorem}\label{approx}
A deterministic polynomial-time algorithm produces a word of length at most $\dist(p)+4$. More precisely, truncate $k$ at $n$ for $n\ge2$ and repeatedly shorten each cycle length $\ell\ge2k$ by $r=k-1$. If $t$ distinct lengths remain, the additive error is at most $\max\{1,\ceil{(2t-3)/r}\}$, in particular at most one when $2t\le k+2$.

For rational $0<\varepsilon\le1$ a uniform deterministic algorithm produces a word of length at most $(1+\varepsilon)\dist(p)$ in time $n^{O(1/\varepsilon)}$, apart from reading the precision. No efficient polynomial-time approximation scheme exists unless $\mathrm{FPT}=\mathrm{W[1]}$.
\end{theorem}

We use the image list of $p$ and binary integers $k,d$. We suppress input reading costs. Degree at most one is trivial. Otherwise cap $k$ at $n$ in the algorithms. Transpositions give $\dist(p)\le n-1$.

\sub{Earlier work}
Smolensky \cite{smol} studies eventual quasipolynomiality of diameters. The earlier project \cite{diam,repo} supplies \eqref{metric} and the closed diameter formula. The diameter can be evaluated with a few arithmetic operations even when individual distances are hard to compute. Section~\ref{alg} gives two permutations of degree $312$ with distances four and five at $k=80$, where the diameter is six. The project notes \cite{branch} already establish variable-cap hardness and polynomial time for each fixed cap. We give a shorter hardness proof.

Cicirello \cite[Sections 3.2.3 and 3.3.1]{cic} gives the equality $\delta_k=D_k$ for $k\le4$ and discusses the cost of finding shortest sequences for larger caps. His three swaps force $M(k)\ge3$ for every $k\ge5$. We prove the matching upper bound at five, determine $M(k)$ for every $k\ge6$, and give a common refinement argument.

Classical transitive factorization bounds \cite{irv} and products of two cycles of prescribed lengths \cite{hkl} concern ingredients of \eqref{metric}. A $k$-shuffle permits an arbitrary permutation of at most $k$ letters. Mohr \cite{mohr} credits Rutter with NP-completeness and a linear-time $(1+1/k)$-approximation for shuffles. Buchwald, Mohr and Rutter \cite{bmr} give an optimal algorithm through five letters in that model. A shuffle can perform two disjoint transpositions in one move. A cycle cannot. Hardness in word length for arbitrary listed generators \cite{lr} allows the list to omit generators that our family must contain.

\sub{Proof outline}
Sections 2--4 prove Theorem~\ref{sharp}. A block of budget $d\ge2$ has capacity $dr+2$. Two formal entries of weight $-1$ convert equality in this bound into a zero sum modulo $r$. A zero sum can leave one side with a budget of just one move for several cycles, the obstruction we saw for two swaps. The exchange repairs this split. Section~\ref{alg} treats exact computation and hardness. Section~\ref{approxsec} shows how to round a fractional partition.

\section{Two marks and an exchange}\label{exchange}

Write $\sigma X$ for the integer sum of a multiset $X$. We distinguish occurrences, even when their values agree. A budget $d$ pays for $X$ if $d\ge1$, $\sigma X\le dr+2$, and $d=1$ implies $|X|=1$. We call a split affordable if both new blocks are nonempty and their budgets sum to at most the old budget.

\sub{Reduction to a full block}
Suppose a block has more than $r$ entries, each at least three. Its budget $d$ is at least four since $3(r+1)>3r+2$. Whenever an entry is at least $r+3$, reduce it by $r$ and the budget by one. The reduced block is still feasible. In any split we can undo this change by returning one unit of budget to the part containing that entry.

All entries are now at most $r+2$. Increase one entry by the unused capacity to make the sum $dr+2$. If the increased entry is at least $r$, separate its original value as a singleton. The remaining entries weigh at most $(d-1)r+2$. The same argument works if any other entry is at least $r$. After splitting, undo the increase, which only lowers the required weight. Thus it suffices to split a full block with all entries in $[3,r-1]$. In particular $r\ge4$.

\sub{Zero sums}
Adjoin two marked entries, each equal to $-1$, to get a multiset $S$ with
\[
 |S|\ge r+3,\qquad \sigma S=dr,\qquad d\ge4.
\]
Work modulo $r$. A zero sum is a nonempty multiset of residue zero. Every zero sum in $S$ has strictly positive integer sum, since marks alone have sum $-1$ or $-2$ and even two marks cannot cancel an ordinary entry. If a proper zero sum weighs $jr$ with $2\le j\le d-2$, erase the marks and give the two sides budgets $j$ and $d-j$. This pays for both.

Assume no such zero sum exists. Then in every decomposition into two zero sums the integer sums are $r$ and $(d-1)r$. Three disjoint zero sums covering $S$ are impossible, since each would have to weigh $r$ and $d\ge4$. Among any $r$ entries there is a zero sum by the prefix sum principle. Choose a decomposition
\[
 S=A\sqcup B,\qquad \sigma A=r,\qquad \sigma B=(d-1)r
\]
maximizing $h=|A|$. Neither side has a proper zero sum. We call such a minimal zero sum an atom. Every atom has length at most $r$, again by prefix sums. Write $|B|=r-s$. Then
\begin{equation}\label{length}
 h\ge s+3,\qquad 3h\le r+8,\qquad r\ge3s+1.
\end{equation}
Indeed a mark reduces the trivial lower bound of three per entry by four.

\begin{lemma}[Exchange]\label{trade}
Let $a$ be an occurrence in $A$ and let $X$ be a nonempty submultiset of $B$ with $\sigma X\equiv a\pmod r$. Either $X$ is a singleton with integer value $a$, or
\[
 \sigma X=(d-2)r+a.
\]
Two disjoint submultisets of $B$ cannot both satisfy the second alternative for entries of $A$.
\end{lemma}
\begin{proof}
Exchange $a$ and $X$. Both new sides are nonempty zero sums. If the new first side weighs $r$, maximality of $h$ forces $|X|=1$, and equality of integer sums gives the value. Otherwise it weighs $(d-1)r$. If two disjoint exchanges have this latter form, their combined weight is at least $2(d-2)r-2$. The unused part of $B$ weighs at least $-2$, giving $(d-3)r\le4$. Equality would require $r=d=4$, both exchanged values $-1$ and both marks in the unused part of $B$, which is impossible.
\end{proof}

\begin{lemma}\label{marks}
At most one mark lies in $A$. Consequently $r\ge3s+5$.
\end{lemma}
\begin{proof}
If both marks lie in $A$, order $B$ cyclically. The $r-s$ boundary residues given by consecutive prefix sums, omitting the repeated last value, are distinct since $B$ is an atom. By \eqref{length} they include three consecutive residues $x,x+1,x+2$. Indeed each of the three translated sets of missing residues excludes only $s$ possible starting points.

In one circular order the two successive arcs have sums $1,1$ modulo $r$. Giving each arc one mark produces two zero sums and leaves a nonempty third one, since $h\ge3$. In the other circular order there are two disjoint arcs of residue $-1$. Neither can be a singleton of integer value $-1$. This contradicts Lemma~\ref{trade}. Now $3h\le r+4$ and $h\ge s+3$ give the assertion.
\end{proof}

\section{Dividing a long atom}

Since $r-s>r/2+1$, the normalization below follows from the long minimal zero-sum results of Savchev and Chen \cite[Proposition 10]{sc} and Yuan \cite{yuan}. We state it in terms of coefficient sums to avoid differing index conventions. The subset sum inequality below also appears in \cite[Lemma 2.1]{yuan}. We include the elementary argument used for the formal proof. Let $\Sigma(F)$ denote all subset sums modulo $r$, including the empty sum. Call $F$ zero-free if no nonempty subset has sum zero.

\begin{lemma}\label{norm}
Let $B$ be an atom in $\Z/r\Z$ of length $r-s$, where $r\ge3s+5$. There is a generator $z$ such that, writing each entry as $jz$ with a positive integer coefficient, the coefficients sum to $r$. At least $s+4$ coefficients equal one.
\end{lemma}
\begin{proof}
For a zero-free union $U\sqcup V$ one has
\[
 |\Sigma(U\sqcup V)|\ge|\Sigma(U)|+|\Sigma(V)|-1.
\]
After translation by $-\sigma V$ the left-hand set contains $\Sigma(U)$ and $-\Sigma(V)$, which intersect only at zero. In particular $|\Sigma(F)|\ge |F|+1$. A pair of unequal residues contributes three to this lower bound instead of two.

We claim that if $|F|=L\ge2s+2$, $F$ is zero-free and $|\Sigma(F)|\le L+1+s$, some residue occurs at least $L-s$ times. Take a most frequent residue $z$. If any different residue occurs, remove a pair consisting of $z$ and that residue. The preceding inequality forces $s\ge1$ and the remainder satisfies the claim's hypotheses with $L-2,s-1$. By induction it contains $L-s-1$ or more copies of some $y$. If $y=z$ we are done. Otherwise the original frequencies of $y$ and $z$ are each at least $L-s-1\ge L/2$. The only possible tie has $L=2s+2$ and both frequencies $L/2$. In that case the removed second entry had to be $y$, contradicting the count left in the remainder.

Delete one entry of $B$ and apply the claim with $L=r-s-1$. Thus $B$ contains at least $r-2s-1\ge s+4$ copies of $z$. Put $t=s+2$. For an entry $y\ne z$, take $t$ copies of $z$ and $y$ inside a deletion of one other entry of $B$. This zero-free subcollection has at most $t+2+s$ subset sums, since each omitted entry of the deletion contributes at least one more. The sets
\[
 \{iz:0\le i\le t\},\qquad \{y+iz:0\le i\le t\}
\]
each have size $t+1$ and must intersect. Zero-freeness implies $y=jz$ for $1\le j\le t$.

Give copies of $z$ coefficient one and let $R$ be the total coefficient sum. Every integer from zero to $R$ is a subset sum of coefficients. Start with the ones and append the other coefficients, each at most $s+2$. The order of $z$ divides $R$. If it were smaller, a proper nonempty subcollection would have that order as its coefficient sum, contradicting minimality. As $R\ge r-s>r/2$ and $R$ divides $r$, we have $R=r$.
\end{proof}

The next lemma uses greedy placement as in the theory of generating partitions \cite[Lemma 2]{jc}. Here the bound on the coefficient excess will guarantee that every placement succeeds.
\begin{lemma}\label{reserve}
With the coefficients of Lemma~\ref{norm}, let $i,j\ge1$ and $i+j\le r$. There are disjoint groups of coefficient sums $i,j$, each having at least two entries if its requested sum is at least two.
\end{lemma}
\begin{proof}
Reserve a one for each group. Fill boxes of capacities $i-1,j-1,r-i-j$ using the remaining coefficients. The excess $\sum(x-1)$ over all coefficients $x$ is $s$. If $s=0$, simply fill all three boxes with ones. Otherwise place coefficients greater than one in nonincreasing order. The largest is at most $s+1$ and fits since the initial total capacity is $r-2\ge3s+3$. Every subsequent coefficient $x$ satisfies $2(x-1)\le s$. If it failed to fit, the remaining capacity would be at most $3(x-1)$, yet at least $x+s+2$ units remain, counting the unused ones. This is impossible. Fill the remaining capacity with ones and return the two reserved entries.
\end{proof}

\section{Why the bound is sharp}

\sub{The last exchange}
Continue under the assumption of Section~\ref{exchange}. By Lemmas~\ref{marks} and~\ref{norm} we may use the generator $z$ for $B$. Each entry of $A$ is nonzero modulo $r$, so it too has a unique coefficient in $[1,r-1]$ with respect to $z$.

Suppose two occurrences $a,b$ in $A$ have coefficients $i,j\ge2$. If $i+j\le r$, Lemma~\ref{reserve} gives two disjoint groups in $B$ of residues $a,b$, each with at least two entries. Both must satisfy the second alternative of Lemma~\ref{trade}, a contradiction. If $i+j>r$, apply Lemma~\ref{reserve} to $r-i,r-j$. Adjoin $a,b$ to the respective groups. These two zero sums leave a third, since $h-2\ge1$. This too is impossible.

Thus at least $h-1$ entries of $A$ have residue $z$. Every entry of $A$ lies in $[-1,r-2]$, since the other entries include at least two terms and sum to at least two by Lemma~\ref{marks}. Hence the $h-1$ entries agree as integers, say with value $u$. There is at most one mark in $A$, so $u\ge3$ and $(h-1)u\le r+1$. A mark in $B$ has coefficient $j\le s+1$, by the total excess $s$. But $ju+1$ is divisible by $r$ and
\[
  1\le ju+1\le(h-2)u+1\le r+2-u<r.
\]
This contradiction proves that every block of more than $r$ cycles admits an affordable split. Iterating strictly decreases the size along each branch and gives the bound $r$.

\sub{Small caps}
For $r\le3$ a block of $m\ge2$ entries weighs at least $3m>(m-1)r+2$, so its budget is at least $m$. Shorten entries as in Section~\ref{exchange} until all are at most $r+2$. The same lower bound still holds, so the singletons are affordable. Restore each removed unit of budget to its own singleton.

For $r=4$ it remains to split blocks of four. After shortening, their budget $d$ is at least three. Separate an entry of weight at least four if present. The rest weigh at most $4(d-1)+2$. If all four weights are three the remaining three weigh nine and fit in two moves.

\sub{Sharpness}
Consider the ten swaps from the introduction. At $k=11$ their total weight is $30$, so three moves suffice. A split at this price would have to pay one move for a single swap and two for the other nine. Their weight $27$ exceeds the capacity $22$.

For $r\le3$ take one transposition. For $r=4$ three transpositions cost two and cannot split at that price. For $r=5$ use weights $(4,4,3,3,3)$, and for $r\ge6$ use $r$ transpositions. In both latter cases the whole block costs three. A proper partition of more than three cycles costing at most three must consist of a singleton and a block costing two. Removing any one entry leaves weight at least $13>12$ for $r=5$ and $3(r-1)>2r+2$ for $r\ge6$. Each example is realized on fresh letters by taking a cycle of length $w-1$ for each weight $w$. This proves Theorem~\ref{sharp}.

\section{Computing a shortest word and deciding a move budget}\label{alg}

We prove Theorem~\ref{hard}, beginning with the algorithm. Its running time depends exponentially on the largest allowed move size. The hardness argument later in this section instead varies the number of moves.
\sub{An algorithm parameterized by the cap}
First use the shortening rule from \cite{branch}. Replacing $\ell\ge2k$ by $\ell-r$ reduces the optimum by exactly one. In a singleton this follows from $\ceil{(\ell-1)/r}$. In a larger block the shortened weight is at least $k+5$, so its ceiling is at least two, and adding $r$ increases its cost by one. This holds partition by partition. Retain the total removed cost.

Write $u_w$ for the remaining multiplicities, $3\le w\le 2r+2$, and put $N=\sum_w u_w$. Return the empty word if $N=0$. We use an integer arc flow, following the packing formulations of Val\'erio de Carvalho \cite{vc} and Brand\~ao and Pedroso \cite{bp}. The price in \eqref{metric} allows us to reuse capacity states. This introduces directed circuits, which we handle explicitly.

\sub{Capacity states}
Use a source $s$, a sink $z$ and states $0,\ldots,2r-1$ recording unused capacity. For every available weight $w$ introduce the following arcs, each consuming one item of type $w$.
\begin{itemize}
\item If $w\le r+2$, go directly from $s$ to $z$ at cost one.
\item From $s$ go to $2r+2-w$ at cost two.
\item From a state $a$ go to $a+jr-w$ at cost
$j=\max(0,\ceil{(w-a)/r})$.
\end{itemize}
From each state also allow a free exit to $z$ consuming nothing. The first state lies in range since $3\le w\le2r+2$. A zero-cost item transition decreases the state, and a positive payment leaves less than $r$ units. Even for $r=1$, no transition costs more than four.

For the opening example, pay two to open a block of capacity ten. The three swaps take the walk through states $7,4,1$, then it exits for free. The final unit of capacity goes unused.

A walk beginning at cost two and consuming total weight $W$ ends, before its exit, with $2r+2+Jr-W$ unused units, where $J$ is the sum of subsequent payments. If $J>0$, the final state is below $r$ since this holds after the last positive payment. Thus the cost is exactly $\max(2,\ceil{(W-2)/r})$. The direct arc handles cheaper singletons. Every partition therefore gives a flow of its price.

\sub{Recovering a partition}
Require nonnegative integer arc counts, flow conservation at the states, prescribed totals $u_w$ on all arcs of each type, and at least one departure from $s$. Decompose the flow into source-to-sink paths and directed circuits. Every circuit consists of item transitions. Summing the state changes around it shows that its weight is $jr$ for its cost $j>0$. Append all circuit items to any one path block and add their costs to its budget. Capacity remains sufficient. Even a direct singleton now has budget at least two if it received any items. The resulting partition costs at most the flow cost. The departure condition matters. For $r=6$ two weights of three alone could circulate from zero to three and back at cost one.

\sub{Running time}
Test a budget $D\le n$ by adding a cost row with slack and a departure row with surplus. The resulting system $Ax=b$ has $m=O(k)$ rows and $O(k^2)$ columns. Each column has absolute sum at most $C=7$, counting at most two incidences, one type and at most four for payment and departure together. We give a direct version of the balanced splitting method of Jansen and Rohwedder \cite[Section 3]{jr}.

A feasible solution uses $N$ consuming arcs, at most $N$ exits, at most $N$ surplus units and at most $D$ slack units. Pad its multiset of columns by zeros to size $L$, the least power of two at least $3N+D$. Any even multiset of columns splits into equal halves whose sums differ from half its sum by at most $C(m+1)$ in $\ell_1$ norm. Indeed assign each occurrence coefficient $1/2$ and move to a vertex of the unit box subject to preserving the sum of coefficients and the weighted column sum. At most $m+1$ coefficients remain fractional by linear dependence. Their sum is integral. Round that many up and the others down. The triangle inequality gives the claimed error for each half.

At depth $i$ of recursive splitting each sum is within $2C(m+1)$ of $b/2^i$ by the geometric series. Round the center coordinatewise and enlarge the radius by $m$. There are at most $2^m\binom{m+2C(m+1)+m}{m}=2^{O(m)}$ integer candidates by signs and weak compositions. At depth $\log_2 L$ retain only columns of $A$ or zero. Going up, retain a candidate precisely when it is the sum of two retained children, allowing repetition. Accept if $b$ is retained at the root. The splitting argument gives completeness and the tree gives a certificate by summing its leaves. Testing all pairs still costs $2^{O(k)}$ per level up to polynomial factors. Coordinates have polynomial bit length. Binary search, predecessor pointers and the reconstruction below give a shortest word.

The count dynamic program of \cite{branch} already suffices for fixed $k$. After shortening, store remaining multiplicities and the weight and cardinality category (empty, one, many) of the current block. Append a remaining cycle or close a nonempty block at its exact price. Every partition can be ordered this way. The resulting $n^{O(k)}$ bound has a parameter-dependent exponent. Omitting the category breaks the pricing rule even at $k=5$, where one 5-cycle and two transpositions have equal weight.

\sub{Hardness by saturation}
\begin{lemma}[Saturation]\label{sat}
Suppose every weight is strictly less than $k$ and the total is $dk$. Then $\dist(p)\ge d$. Equality holds precisely when $d$ is even and the weights partition into $d/2$ groups of weight $2k$ each.
\end{lemma}
\begin{proof}
A cost-one block weighs less than $k$. A block of cost $s\ge2$ weighs at most $s(k-1)+2=sk-(s-2)$. Thus equality in the sum forces every block to cost two and weigh $2k$. Conversely each such group costs two.
\end{proof}

This also shortens the old hardness proof on standard 3-PARTITION inputs. Take $3m$ positive integers $B/4<a_i<B/2$ summing to $mB$. Use weights $4a_i$, cap $2B$ and budget $2m$. Each full group corresponds to sum $B$ and therefore has exactly three entries. The degree is $4mB-3m$, polynomial on the strongly hard unary family \cite{gj}. NP membership follows because at most $n-1$ explicit cycles suffice for a yes certificate, and their lengths, distinct letters and product can be checked in polynomial time. This proves strong NP-completeness.

\sub{A one-unit promise}
Use Unary Bin Packing with $b\ge1$ bins of positive integral capacity $B$ and positive integral sizes $a_i$. Jansen, Kratsch, Marx and Schlotter \cite{jkms} prove W[1]-hardness in $b$. Their additive-one algorithm allows one extra bin. Here we distinguish adjacent values of a different objective.

Let $N$ be the input length and $S$ the sum of the unary item sizes. Accept an empty list. Reject any item exceeding $B$ or total $S>bB$. Otherwise accept if $B\ge S$ or if there are at least as many bins as items. Map these cases to the fixed yes or no example below. On the remaining branch $b$ is smaller than the item count and $B<S\le N$, even with $b,B$ encoded in binary.

Add $bB-S$ unit items. A feasible packing extends by filling the vacant places, and deleting the units recovers a packing. Put
\[
 d=2b,\qquad k=8bB.
\]
For each padded item of size $a$ use weight $4ba$ and add $2b$ auxiliary weights $6bB$. Realize weight $w$ by a cycle of length $w-1$ on fresh consecutive letters. The output has only odd nontrivial cycles. All weights are below $k$ and their sum is
\[
 4b^2B+12b^2B=dk.
\]
By Lemma~\ref{sat} we need $b$ groups of weight $16bB$. Three auxiliary weights exceed this, so every group receives exactly two. The remaining capacity $4bB$ encodes precisely one filled bin. Conversely every filled packing gives the groups.

Pooling all cycles gives cost at most $d+1$, since $dk\le(d+1)(k-1)+2$ for $d\le k+1$. The degree is at most $16b^2B\le16N^3$ on the nontrivial branch. The image list takes one write per letter, with $O(\log N)$ bits per image. The parameter doubles on this branch and is constant on trivial cases. This proves the W[1]-hardness assertion.

For $b=2,B=5$, compare $(3,3,2,2)$ with $(3,3,3,1)$. Both give $k=80$, four auxiliary weights $60$ and degree $312$. The first packs and has distance four. The second cannot place three items of size three in two bins and has distance five. The diameter at these same parameters is six.

\sub{Small move budgets}
For $d=0$ test identity. Otherwise enumerate ordered compositions of each positive budget at most $d$, also accepting identity. For each part $s$ open a labeled box of capacity $sr+2$, allowing at most one cycle when $s=1$. Assign cycles one at a time, retaining all reachable vectors of loads. A positive load marks an occupied box. Accept if every cycle fits. Empty boxes may be discarded. The block formula proves both directions. Truncate capacities at total weight $\le 3n/2$. There are at most $2^d$ compositions and $(1+3n/2)^d$ states per layer, giving $n^{O(d)}$ time.

\section{How four extra moves suffice}\label{approxsec}
To prove Theorem~\ref{approx}, we first allow fractional copies of blocks. After rounding down, we put all remaining cycles in a single block. Its price is what makes the additive guarantee possible.
\sub{A sparse fractional partition}
Return the empty word for the identity. After shortening as in Section~\ref{alg}, let $t$ be the number of occurring weights and $u$ their multiplicity vector. A pattern is a vector $0\ne v\le u$ of nonnegative integers with $\|v\|_1\le M(k)$. Write $w(v)$ and $c(v)$ for its weight and price. Use the configuration relaxation in the tradition of Gilmore and Gomory \cite{gg},
\[
  \lambda=\min\left\{\sum_v c(v)x_v:\ \sum_v vx_v=u,\quad x_v\ge0\right\}.
\]
By Theorem~\ref{sharp} the integral optimum equals the shortened distance.

Here we use a separate, acyclic graph for the linear program \cite{bp,dl}. Process one type per layer. Record the cardinality and weight so far, bounded respectively by $M(k)$ and $(2r+2)M(k)$. An arc chooses the multiplicity of the next type up to its availability and the remaining cardinality allowance. Charge the exact price on the final exit and forbid empty exits. Send nonnegative real flow from the empty start state to the sink with total multiplicity of each type equal to its demand. Every pattern gives a path. Conversely, subtracting successive bottleneck path flows decomposes any feasible flow into patterns of the same total value. Each step removes an arc and a common denominator for the original rational flow suffices throughout.

Since $k\le n$, this rational linear program has polynomial size. Decompose a polynomial-bit optimal solution, restrict the original configuration program to the resulting polynomial list of patterns, and take an optimal vertex. For example, minimize the coordinates successively on the optimal face. The restricted optimum is still $\lambda$ and at most $t$ variables are positive by rank.

\sub{Pooling the remainder}
Keep $\lfloor x_v\rfloor$ copies of each pattern at total cost $I$. The unassigned multiplicities are nonnegative integers. If none remain, stop. Otherwise let $f_v=x_v-\lfloor x_v\rfloor$, $H=\sum_v f_v c(v)>0$ and $B=\ceil{H}$. The unassigned weight $W$ satisfies
\[
 W=\sum_v f_v w(v)\le rH+2\sum_v f_v < rB+2t.
\]
In particular $W\le rB+2t-1$ by integrality. Put
\[
 e=\max\left\{1,\ceil{\frac{2t-3}{r}}\right\}.
\]
Since $B+e\ge2$ and $W\le (B+e)r+2$, a single block pays for the entire remainder. It may exceed $M(k)$, which is permitted for the output and can be corrected by refinement if desired. The total shortened cost is at most $I+B+e=\ceil{\lambda}+e$. Restore the removed cost to get the claimed guarantee since $t\le2r$. The constant error comes from paying for the remainder according to its total weight, regardless of the number of discarded fractional patterns.

\sub{Relative error}
Put $u_0=\ceil{1/\varepsilon}$. Test budgets through $4u_0$ in increasing order using the labeled boxes of Section~\ref{alg}. Stop at the first success. If all tests fail, $4<\varepsilon\dist(p)$ and the additive algorithm suffices. The total time is $n^{O(1/\varepsilon)}$.

\sub{Producing a word}
Retain predecessor pointers and the cycle occurrences assigned to each block. For each algorithm using shortening, restore every shortened cycle within its original block, adding one unit of budget per shortening by the pricing identity. Realize a one-move block directly. For larger budgets use the constructive proofs in \cite{repo}. When two moves suffice, \texttt{split\_all} cuts and joins cycles, recurring on one fewer cycle. Otherwise \texttt{take\_move} selects cycles and performs a split to peel one move and decrease the budget. Support below $k$ goes directly to \texttt{two\_moves}. Each step uses polynomially many scans and compositions of image lists. Total budget is $O(n)$ by the transposition bound and the approximation guarantee, so reconstruction takes polynomial time.

\sub{The obstruction to an efficient scheme}
For $d\ge1$ choose $\varepsilon=1/(2d)$. If $L\le d$, the output length is at most $d+1/2$, hence at most $d$ by integrality. If $L>d$, no word of length at most $d$ exists. An algorithm taking time $f(1/\varepsilon)n^{O(1)}$ would thus decide the W[1]-hard problem of Theorem~\ref{hard} in fixed-parameter time.

\sub{A quantitative transfer}
Consider the prescribed sums of Bringmann, D\"urr and W{\fontencoding{T1}\selectfont\k{e}}grzycki \cite[Lemma 4.1]{bdw}. Given positive integer items and $b\ge2$ positive targets $t_i$ of matching total, let $T=\max_i t_i$. Reject immediately if an item exceeds $T$.

Set $B=3T$ and append one item $3T-t_i$ per target occurrence. The total is $3bT$. Each new item has size at least $2T$, so no bin can contain two. Every bin therefore contains one, and all bins are full. Removing the item indexed by $i$ leaves sum $t_i$. Equal occurrences can be assigned to their indices arbitrarily. Conversely a partition into the prescribed sums extends to full bins by adding the corresponding items.

Use these filled bins in the previous construction, without unit padding. The $b$ appended items are distinct in role from the $2b$ auxiliary cycles. The construction gives
\[
 d=2b,\qquad k=24bT,\qquad n\le dk=48b^2T.
\]

Suppose decision takes $f(d)n^{g(d)}$ time with $g(d)=o(d)$. For any $\delta>0$ choose a fixed $b$ large enough that $\max\{2,g(2b)\}<\delta b$. There are at most $bT$ items, and writing the permutation costs $O_b(T\log(2T))$ bit operations. The solver costs at most $f(2b)(48b^2T)^{g(2b)}$. Thus prescribed sums for this $b$ take $O_b(T^{\delta b})$ time. The same conclusion holds for a feasible-word scheme with time $f(t)n^{o(t)}$ at $\varepsilon=1/t$, using $t=4b$.

This implication by itself gives no lower bound. In light of the reported subexponential algorithms for 3-SAT \cite{oai,anthropic}, we make no claim of optimal exponents based on the Exponential Time Hypothesis. The W[1] reduction uses unary inputs and is independent of this issue.

\clearpage
\section*{How to check the proofs and reproduce the computations}
\begingroup\small
The accompanying software, \emph{Permutation complexity}~\cite{software}, includes the earlier metric and reduction sources. With Lean 4.33.1 and the pinned Mathlib cache installed, run \texttt{sh verify.sh} in the unpacked directory. This builds the 21 project modules into a new directory. The log lists the axioms for 39 named declarations. Only propositional extensionality, classical choice and the quotient axiom occur.

\sub{From weights to permutations}
For Theorem~\ref{sharp}, start with \texttt{Bridge.lean}. Its two final theorems are \texttt{sharp\_word\_metric} and \texttt{least\_block\_limit}. Disjoint products add cycle types. Discard empty blocks and record each cycle length $\ell$ as $\ell+1$. Conversely, subtract one and use \texttt{split\_type} to realize each split by disjoint permutations, even for repeated lengths. Hence discarding empty blocks cannot decrease an optimal budget. The first theorem identifies the least bounded-block budget with the generator distance. The second realizes the examples as permutations and proves minimality of the universal bound. The blockwise refinement is in \texttt{ExactBlocks.lean} and the matching examples in \texttt{Witness.lean}.

\sub{What remains on paper}
The reduction files check packing equivalences, the distance gap and degree bounds. The earlier reduction in \texttt{CycleHardness.lean} uses shifted lengths. The shorter 3-PARTITION argument here uses saturation. In \texttt{Algorithms.lean}, capacity walks start with $2r+2$ units before consuming the first item. Given paid path blocks and circuits, \texttt{flow\_word} realizes their budget. Given a sparse fractional remainder, the retained blocks and the rounded LP lower bound, \texttt{sparse\_word} proves the additive four and one bounds for the shortened permutation. The finer error formula, flow decomposition, solvers, sparse solution construction, restoration after shortening and complexity claims are proved in the text.

\sub{Independent kernel checks}
The supplement's \texttt{kernels} directory contains two additional Lean modules. The first imports only Mathlib and defines a word as a list of legal cycles whose product is the given permutation. The second proves equivalence with the recursive word relation and restates the sharp bound, the packing and prescribed-target gaps, and the two conditional word guarantees. The flow witness retains the original circuit predicate.

The \texttt{lean4export} file contains the 39 declarations above, the seven witnesses and their dependencies. Both Nanoda with a strict three-axiom list and con-leche in verified mode accepted the same export of $19\,400$ declarations. Both rejected a separate copy with the proof of \texttt{PC.rounding} replaced by its type. This check adapts Sutherland's procedure \cite{mit} to a single computer. The checks share an exporter and host. They do not verify the translation of informal statements or the complexity arguments. The supplement records the input digest, commands and checker logs.

\sub{Finite checks}
Run \texttt{python3 -B check.py} to compare \eqref{metric} with breadth-first search on $34\,406$ permutation and cap pairs through degree seven and to check 177 packing examples. Run \texttt{python3 -B check\_sharp.py} for $15\,435$ multiset and cap pairs. These checks use only the Python standard library.

\endgroup
\section*{AI and human involvement}
I directed the research on factorization, complexity, and approximation and requested independent proof checks. I checked the introductory factorization, the sharpness examples, and the statements of the main results. I reviewed the relationship to earlier work and the formal verification reports. I did not independently verify every proof.

OpenAI Codex reviewed the literature, developed the mathematical arguments, wrote the new Lean proofs and Python checks, and drafted the manuscript. Nanoflush RC2 ran a deterministic local search for counterexamples. Separate AI reviewers examined the arguments and attribution before the final Lean integration. One suggested using integrality to sharpen the residual weight bound. The independent kernel checks cover the exported formal proofs. I make no claim of external human peer review.

\end{document}